\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact counts with a common prime denominator on a plane cubic},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Exact counts with a common prime denominator on a plane cubic}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a recursive localisation of the integers
on which solubility of plane cubics is computably enumerable
complete even when each input admits at most one point.
We pass from a binary cubic norm to its direction, select
prime values in prescribed progressions and exclude every
other direction by a unit equation and an upper sieve.
The two coordinates have the same prime denominator.
One additional witness gives polynomial input transformations
and exact counts over intermediate rings in odd cyclic
extensions.
The smooth normalisation preserves every point count and
has nontrivial canonical bundle.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
The representation theorem of Davis, Putnam, Robinson
and Matiyasevich~\cite{DPR,Mat} leaves open how far the
number of witnesses can be reduced over the integers.
Sun and Xie~\cite{SX} obtain four nonnegative or five
unrestricted integers in their preprint. Poonen~\cite{Poonen03}
shows that undecidability persists on suitable recursive
localisations. We study the number of denominators needed
at a point, and whether the same equations acquire new
solutions on extending the ring.

Our previous construction~\cite{Full56} used the surface
\(V(a^3+2b^3)=1\). Inverting \(p=a^3+2b^3\)
allows infinitely many unit multiples of the chosen pair.
Here the two quantities \(a^2b/p,a^3/p\) retain only the
direction. We prescribe an integral change of coordinates
that keeps the chosen directions and excludes the cusp.
For example, taking \(a=41,b=21747\) gives the prime
\(20569704868367\), which remains in both denominators.
Example~\ref{ex:primecusp92} checks the transformed point.

\begin{figure}[ht]
\centering
\begin{tikzcd}
  (a,b,1/p)\arrow[r]& {[a:b]}\arrow[d]\\
  (Y,Z,V)\arrow[r]& (Y,Z)
\end{tikzcd}
\caption{The top arrow identifies unit multiples. The
right arrow uses the cuspidal cubic. The lower arrow
forgets the extra coordinate on the normalisation and
is bijective on the specified ring points.}
\label{fig:directions92}
\end{figure}
Figure~\ref{fig:directions92} separates two steps with
different effects on multiplicities. The analytic input
for the first is the theorem of Heath-Brown and
Moroz~\cite{HBM91}. We include the requisite height
bounds, the quadratic decision argument and the original
prime selection from~\cite{Full56}.

\begin{definition}
Take \(h\) odd, \(q>13\) prime with \(h\mid q-1\),
and \(L\) the degree \(h\) subfield of \(\Q(\zeta_q)\).
Fix a primitive root \(\gamma\bmod q\). Permitted
primes are \(47\bmod60\) and \(\gamma\bmod q\).
Let \(D_0\) be a sufficiently large power of \(q\).
An admissible integer is at least \(D_0\), prime to
\(2q\), of order one at three and divisible by no
permitted prime. Put \(k=4h+3\) and
\[
 \begin{aligned}
 y&=1-2t^3Y,\quad J=t^{k-1}(3Z-1)-y,\quad C=J^3-Yy^2,\\
 T(e,w)&=3((u^2+v^2)^2+u^2),\\
 u&=D_0((6e+1)^2+36),\qquad v=3(4qw+1).
 \end{aligned}
\]
Write \(\mathbb N=\{0,1,\ldots\}\), let \(W\subseteq
\Z\times\mathbb N\), and put \(W_e=\{j:(e,j)\in W\}\),
empty when \(e\notin\Z\). The bound \(b_0\) is a computable
nondecreasing unbounded function on \(\mathbb N\).
\end{definition}
\begin{restated}{th:cusp92}
Let \(W\) be computably enumerable, and let \(b_0\)
be a computable nondecreasing unbounded function as in
Theorem~\ref{th:prime91}. There are an infinite recursive
set \(S\) of rational primes inert in \(L\), all
\(47\bmod60\), and a computable function
\((e,j)\mapsto w_{e,j}\in\Z_{>0}\) on \(\Z\times\mathbb N\)
with the following properties.
\begin{enumerate}
\item Simultaneously for every ring
\(\Z[S^{-1}]\subseteq B\subseteq\mathcal O_L[S^{-1}]\)
and every \(e\in B\), the solutions in \(B^3\) of
\[
                  C(T(e,w),Y,Z)=0
\]
are in bijection with \(W_e\). For \(j\in W_e\)
there is just one solution with \(w=w_{e,j}\).
The two remaining coordinates are positive rational
numbers with the \emph{same} reduced denominator \(p\in S\).
Distinct pairs \((e,j)\) use distinct primes.
\item For any admissible integer \(t\), the plane cubic
\(C(t,Y,Z)=0\) has at most one point in \(B^2\).
At \(t=T(e,w_{e,j})\) it has a point if and only if
\((e,j)\in W\). Its projective model is geometrically
integral with one ordinary cusp, which gives no ring point.
\item The set \(S\) satisfies
\(\#(S\cap[1,X])\le b_0(\lfloor X\rfloor)\)
and \(\sum_{p\in S}p^{-\epsilon}<\infty\)
for every \(\epsilon>0\). Over the localisation at \(S\)
of every order in any number field, single equations of
degree at most two are decidable uniformly.
\end{enumerate}
The polynomial in \eqref{eq:ternary92} has degree \(12k-9\)
in its three witnesses, hence degree \(75\) when \(h=1\).
The support and the positive integers \(w_{e,j}\) can
be constructed effectively.
\end{restated}

For the next result use \(m=t\) and the system
\(yV=J^2,\ yY=JV,\ JY=V^2\).
\begin{restated}{th:smooth92}
Use the support of Theorem~\ref{th:cusp92} and the
same rings \(B\).
\begin{enumerate}
\item At every admissible integer \(t\), projection
to \(Y,Z\) is a bijection from the \(B\)-points of
\eqref{eq:minor92} to those of \(C=0\).
The same holds after \(t=T(e,w)\), for every \(e\in B\),
with \(w\) retained. The extra coordinate is positive
rational with the same prime denominator as \(Y,Z\).
\item At fixed admissible \(t\) the system is a smooth
geometrically integral affine curve over \(L\), isomorphic
to the projective line minus one closed point of degree
three. After substitution, for fixed \(e\), it is a smooth
geometrically integral surface. These are the normalisations
of the respective hypersurfaces.
\item Neither smooth variety becomes a smooth affine
hypersurface over \(L\) after taking a product with
any affine space.
\end{enumerate}
In particular one equation of degree four in three
witnesses has the same counts at fixed admissible \(t\).
There is also one equation in four witnesses with polynomial
input transformation and the exact counts of
\eqref{eq:ternary92}. Its witness degree is \(16(k-1)+4\).
\end{restated}

The statement about smoothness refers to the system.
The chosen ring matters for both theorems. They do not
settle the three- or four-variable problems over \(\Z\).

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the usual absolute values on \(K\),
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\section{Quadratic equations over the selected rings}
We record the uniform reduction from the accompanying
manuscript~\cite{Full56}. It explains why the insertion
of auxiliary primes is needed.
\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). 
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\begin{theorem}\label{th:uniform89}
Suppose \(S\) is a recursive infinite set of primes
in a fixed invertible class \(a\bmod b\) with \(b>1\). Suppose it meets every
compatible Frobenius class in every finite Galois
extension of \(\Q\) infinitely often. Then single
equations of degree at most two are decidable uniformly
over all \(\mathcal A[S^{-1}]\), where \(\mathcal A\)
is an order in a number field.
\end{theorem}
\begin{proof}
For a finite Galois extension \(M/\Q\), compatibility
is tested by listing elements of the Galois group of
the compositum with \(\Q(\zeta_b)\) whose image on
that cyclotomic field is the automorphism of exponent \(a\).
Every class obtained by restriction to \(M\) is met
infinitely often by hypothesis, and the other unramified
classes do not occur.
Now let \(F\) be arbitrary. Put \(T_F=\{v:v\mid p,\ p\in S\}\).
We can decide \(\Phi_{T_F}(D,C)\) for every finite Galois
extension \(D/F\). Take its normal closure \(M/\Q\).
Above rational primes ramified in \(M\), check the finitely
many places directly. For the other primes enumerate
\(g\in\operatorname{Gal}(M/\Q)\). Let \(j\) be the least
positive exponent with \(g^j\) fixing \(F\) pointwise.
Keep \(g\) if \(g^j|_D\in C\). Indeed for a place of \(M\)
with rational Frobenius \(g\), its residue degree over
\(\Q\) is the order of \(g\), and the decomposition group
over \(F\) is the intersection of \(\langle g\rangle\)
with \(\operatorname{Gal}(M/F)\). The place below in
\(F\) has residue degree \(j\) and its Frobenius on
\(D\) is \(g^j|_D\). All choices of a place above the
rational prime are accounted for by using every conjugate
of \(g\). Test the retained classes for compatibility as
above. In particular quadratic nonsplitting is decidable
by also checking ramified places. Proposition~\ref{prop:quad89}
applies to \(T_F\).

Finally take a positive integer \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\).
The image of \(\mathcal A[S^{-1}]\) modulo
\(m\mathcal O_F[S^{-1}]\) is computable by taking
the image of the order in the finite quotient and
discarding the components over inverted primes.
The whole ring is the preimage of this finite list.
Substitute each residue tuple plus \(m\) times unrestricted
variables in \(\mathcal O_F[S^{-1}]\), preserving degree.
This proves the uniform decision assertion.

\end{proof}

\section[One prime denominator on a quartic]{A quartic surface with a single prime in the denominator}
\label{sec:prime91}

We change the two linear factors of the reciprocal equation
to an irreducible binary cubic form. This makes it possible
to use just one prime. Multiplication by units now gives
other solutions on the same line. We count the directions
and identify one point on each of them without ambiguity.

For an infinite set \(S\) of primes put
\(R=\Z[S^{-1}]\), \(\mathcal P_S=\{1/p:p\in S\}\). Set
\begin{equation}\label{eq:surface91}
\begin{aligned}
 f(t)&=3+27t+81t^2,& A&=3X-1,\\
 B&=-f(t)A+f(t)^8(1+3Y),&
 F(A,B)&=A^3+2B^3,\\
 P(t,X,Y,V)&=V F(A,B)-1 .
\end{aligned}
\end{equation}
A direction is the projective point \([A:B]\).
For fixed rational \(t\) the change from \(X,Y\) to
\(A,B\) is an invertible affine change over \(\Q\).

For \(v,t\in\mathbb N=\{0,1,\ldots\}\) put
\begin{equation}\label{eq:order91}
         v\preceq t\quad\Longleftrightarrow\quad
                3 f(v)^8\mid f(t)-f(v).
\end{equation}
This is a partial order. In particular \(f(v)\mid f(t)\)
and \(v\le t\) if \(v\preceq t\). Transitivity follows by
adding the two differences.

\begin{theorem}\label{th:prime91}
Let \(W\subseteq\mathbb N^2\) be computably enumerable,
and let \(b_0\) be a computable nondecreasing unbounded
function on the natural numbers. There exists an infinite
recursive set \(S\) of primes congruent to \(47\) modulo
\(60\), with
\[
 \#(S\cap[1,z])\le b_0(\lfloor z\rfloor),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0),
\]
having the following properties.
\begin{enumerate}
\item There is a distinct direction \([a:b]\) for each
\((t,j)\in W\), with \(a,b\) positive coprime integers and
\(p=F(a,b)\in S\). Different pairs use different primes.
At any \(v\in\mathbb N\) the directions of solutions of
\(P(v,X,Y,V)=0\) over \(R\) are precisely the directions
attached to \((t,j)\in W\) with \(v\preceq t\).
\item In each such direction the full solution set in
the transformed coordinates at \(v\) is
\begin{equation}\label{eq:orbit91}
       (u a,u b,1/(p u^3)),\qquad
       u\in R^\times,\quad u\equiv1\bmod 3R .
\end{equation}
It contains exactly one point with \(V\in\mathcal P_S\),
and that point has \(X,Y\in\Z_{>0}\).
\item Over the same support, single equations of degree
at most two in any number of variables are decidable
uniformly over \(\mathcal O[S^{-1}]\) for every order
\(\mathcal O\) in every number field.
\end{enumerate}
Each fibre at a rational parameter is a smooth geometrically
integral rational surface of degree four.
\end{theorem}

In particular, all computably enumerable downward closed
sets for \eqref{eq:order91} arise as solubility sets on
nonnegative inputs. We will show that the order admits
recursive antichains of natural density arbitrarily close
to one. On such a domain we obtain arbitrary counts with
a single prime denominator. The equation does not have
an integer point at these inputs, since \(u a,u b\)
integral would force \(u\) integral.
\subsection{Directions over a finite support}

Let \(T\) be a finite set of primes \(47\bmod60\) and
put \(R_T=\Z[T^{-1}]\). Only nonnegative integer parameters are used.
Write \(m=f(t)\). Then \(v_3(m)=1\), and every prime
divisor of \(m\) other than three is one modulo three,
since \(f(t)=\Phi_3(1+9t)\). Thus \(m\) is prime to
every permitted support.
Call \((t,[a:b])\) admissible over \(T\) if the direction
occurs at \(t\) over \(R_T\). Take a primitive integral
representative with \(a\equiv-1\bmod3\) when possible.
The conditions are exactly
\begin{equation}\label{eq:dir91}
 \begin{gathered}
     a\equiv-1\bmod3,\qquad F(a,b)\in R_T^\times,\\
     \frac{b+f(t)a}{f(t)^8}\ \in\ 1+3R_T .
 \end{gathered}
\end{equation}
In fact \(A,B\) at a solution are a unit times a primitive
integer pair since \(F(A,B)\) is a unit. Reduction at
three fixes the sign of the primitive pair, and the
multiplier must be one modulo three. The last condition
is unchanged by such scaling. Conversely \eqref{eq:dir91}
gives \(X,Y,V\) over \(R_T\) by direct division.
For a fixed pair and parameter the last test is exactly
\[
                b+ma\equiv m^8\pmod{3m^8}
\]
over the ordinary integers, independently of \(T\).
In particular \(b+ma\) is a nonzero multiple of \(m^8\),
which gives
\begin{equation}\label{eq:pmass91}
                 m^7\le (7/3)\max(|a|,|b|).
\end{equation}

\begin{lemma}\label{lem:finite91}
The admissible list over \(T\) is finite and computable.
It is empty for \(T=\varnothing\). When \(\#T\) is
bounded and its primes are at most \(Z\), every
primitive pair with \(F(a,b)\in R_T^\times\) has
\(\log\max(|a|,|b|)\le Z^{o(1)}\).
\end{lemma}
\begin{proof}
Write \(\theta=\sqrt[3]{2}\), let \(\zeta\) be a primitive
cube root of unity and put \(\beta_j=a+b\zeta^j\theta\).
These are units outside \(T\) in \(\Q(\theta,\zeta)\).
Since
\(\beta_0+\zeta\beta_1+\zeta^2\beta_2=0\),
the ratio \(-\zeta\beta_1/\beta_0\) and its complement
are both units there. This ratio is an invertible
fractional linear function of \([a:b]\). Use the
effective two-term unit equation~\cite{GY36} for the
finite enumeration, and Lemma~\ref{lem:twounits88}
for the uniform bound. The height of a primitive pair
differs from that of the ratio by \(O(1)\) on the
logarithmic scale. Now apply \eqref{eq:pmass91}.

For the empty list first consider a unit of
\(\Z[\theta]\). Up to sign and multiplication by a power
of \(\theta-1\) its real value lies in
\([1,1+\theta+\theta^2)\), since
\((\theta-1)(1+\theta+\theta^2)=1\).
Its complex values have modulus at most one.
Inverting the three embeddings, the coefficient of
\(\theta^j\) is strictly between \(-1\) and \(2\)
for \(j=0,1,2\), since \(1+\theta+\theta^2<4\).
Thus each is zero or one. The elements \(1,\theta,\theta^2\)
have norms \(1,2,4\), the pairwise sums have norms
\(3,5,6\), and the sum of all three is the excluded
endpoint. Hence the reduced unit is one.

If \(F(a,b)=\pm1\), the element \(a+b\theta\) is such
a unit. In \eqref{eq:dir91} we have \(3\mid b\).
As \((\theta-1)^3=1+3\theta-3\theta^2\), reduction
modulo three in this order shows that the exponent
is \(3k\). For \(k\ne0\) the coefficient of \(\theta^2\)
in \((1+3\theta-3\theta^2)^k\) has valuation \(1+v_3(k)\).
The linear term gives \(-3k\), while every higher term
has valuation at least \(v_3(k)+j-v_3(j)>1+v_3(k)\)
for \(j\ge2\), also in the convergent expansion for
negative \(k\). Thus \(k=0\), contrary to \eqref{eq:pmass91}.
\end{proof}

\subsection{Controlling all directions at a new prime}

\begin{lemma}\label{lem:plane91}
Fix the old support \(T\).
\begin{enumerate}
\item Among permitted primes \(p\in[Z,2Z]\), at most
\(Z^{2/3+o(1)}\) admit any primitive integer pair
\((a',b')\) with \(p\mid F(a',b')\) and
\(F(a',b')\in R_{T\cup\{p\}}^\times\).
\item Among pairs \(1\le a,b\le C Z\), for fixed \(C\),
giving a permitted prime \(p=F(a,b)\notin T\), at most
\(Z^{1+o(1)}\) admit a primitive pair satisfying the same divisibility
and unit conditions as in (i), with
\([a':b']\ne[a:b]\).
\end{enumerate}
\end{lemma}

\begin{proof}
In \(K=\Q(\theta)\), the order \(\Z[\theta]\) has
discriminant \(-108\). For \(p\equiv47\bmod60\), cubing
is bijective modulo \(p\), so the factorisation type
of \(p\) in \(K\) is \((1,2)\). Only the prime
\(\mathfrak p\) of degree one can divide
\(\beta=a'+b'\theta\). Indeed reduction at the other
prime would force \(p\mid a',b'\). The field has class
number one. Its Minkowski bound is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and any ideal of norm
two is the unique prime \((\theta)\) above two, by
\(\theta^3=2\) and \(N\theta=2\).

Take \(\pi_0\) generating \(\mathfrak p\), balanced by a
unit so all its archimedean moduli are \(O(p^{1/3})\).
For (ii) take instead \(\pi_0=a+b\theta\).
In that case \(p\le 3C^3 Z^3\), so the uniform height
bound with this larger cutoff is still \(Z^{o(1)}\).
Only part (i) restricts \(p\) to the dyadic interval.
In either case
\[
            \beta=\epsilon\pi_0^j,\qquad
            1\le j\le Z^{o(1)},\qquad
            h(\epsilon)\le Z^{o(1)}.
\]
Here \(h\) is absolute logarithmic height and \(\epsilon\)
is a unit outside the fixed support over \(T\).
Indeed Lemma~\ref{lem:finite91} bounds the logarithm
of the absolute norm of \(\beta\), hence \(j\), and
\(h(\pi_0)=O(\log Z)\). There are \(Z^{o(1)}\) possibilities
for \((j,\epsilon)\) by the fixed unit lattice.

For each such choice require the coefficient of \(\theta^2\)
in \(\epsilon\pi_0^j\) to vanish. In (i) this is a
nonzero polynomial of degree \(j\) in the three
integral basis coordinates of \(\pi_0\). Its differential
at one is the coefficient functional applied to
multiplication by \(j\epsilon\), which is nonzero.
The coordinates are \(O(Z^{1/3})\). A nonzero polynomial
of degree \(j\) on a three-dimensional grid of side \(L\)
has at most \(jL^2\) zeros by induction and the univariate
root bound. This proves (i).

In (ii) the same polynomial restricted to \(a+b\theta\)
can vanish identically only if \(j=1\) and
\(\epsilon\in\Q^\times\). Indeed the constant and linear
terms in \(b\) force \(\epsilon\) and \(\epsilon\theta\)
into the span of \(1,\theta\), hence \(\epsilon\) is
rational. The quadratic term then forces \(j<2\).
The identity gives the same direction. In all other
cases the two-dimensional grid bound is \(O(j Z)\).
This gives (ii).
\end{proof}

If the primitive pair uses only \(T\), the earlier
congruence test is unchanged. Thus part (i) allows
auxiliary primes to be added in any fixed compatible
Frobenius class.
\subsection{A prime value avoiding the other parameters}

\begin{lemma}\label{lem:oneprime91}
For any \(t\in\mathbb N\) there are arbitrarily large
permitted primes \(p\) whose addition gives just one
new direction in the admissible list. This direction
occurs precisely at \(v\preceq t\). It has
a primitive representative \(a,b>0\) with \(F(a,b)=p\).
The resulting \(X,Y\) at this representative are positive.
Such a prime can be found by a terminating search.
\end{lemma}

\begin{proof}
Put \(m=f(t)\). Fix an integer
\(L>\max(5,m,\max(T\cup\{1\}))\), to be increased
depending on this parameter. Take
\[
       M=3m^8\cdot4\cdot5
         \prod_{\substack{5<\ell\le L,\ \ell\nmid m\\\ell\ {\rm prime}}}
           \ell .
\]
Choose a fixed residue pair \((a_0,b_0)\bmod M\) as follows.
Modulo \(3m^8\) take
\[
        a_0=-1,\qquad b_0=-f(t)a_0+f(t)^8.
\]
The norm is a unit there. Modulo four take \((1,1)\).
At five and the remaining primes of \(M\) take \((0,1)\).
Thus \(F(a_0,b_0)\) is prime to \(M\) and is \(47\bmod60\).
Moreover at primes \(\ell\le L\) outside \(m\), the
second coordinate is a unit.

Consider the pairs
\[
 a=a_0+M u,\qquad b=b_0+M v,\qquad
             Z<u,v\le Z+H,\quad H=Z(\log Z)^{-c}.
\]
By Heath-Brown and Moroz~\cite[Theorem~2]{HBM91}
there are \(\gg H^2/\log Z\) distinct prime values of
\(F(a,b)\), for a suitable positive \(c\). Here their
module is spanned by \(1,\theta\), their step is
\(M\) and their translating element is \(a_0+b_0\theta\).
The ideal by which they divide has norm one.
There is no fixed prime divisor, by the specified residues
and the pair \((1,0)\) modulo any prime outside \(M\).
The leading norm at \((1,1)\) is positive.

The lower bound constant can be taken independent of \(L\),
although the threshold in \(Z\) may depend on \(L\).
Indeed in (2.32)--(2.36) and (3.1) of~\cite{HBM91}
the local \(\Gamma(\ell)\) is unchanged away from the
step, by invertible translation and scaling. At a prime
of the step it is zero by the unit condition. The factor
\(1-\Gamma(\ell)\) thus increases or stays the same,
and the additional factors \((1-\ell^{-2})^{-1}\)
are at least one. Compare with the same form at step one.

Each prime value yields a primitive pair satisfying
\eqref{eq:dir91} at \(t\), with \(X,Y>0\) for large \(Z\).
The occurrence of any other new direction costs
\(O_{M}(Z^{1+o(1)})\) pairs by Lemma~\ref{lem:plane91}.
We must still exclude unintended parameters for the same
direction. This is needed even for counting just one output.

\paragraph{The additional congruence.}
Suppose the pair passes at \(v'\) and write \(m'=f(v')\).
Primitivity and \(m'^8\mid b+m'a\) imply that at each
\(\ell\mid m'\) the first coordinate is a unit and
\(v_\ell(b)=v_\ell(m')\). The same holds for \(m\).
Thus every prime common to the two numerators has the same
order in both. If \(m'\mid m\), then
\(m^8\equiv m'^8\bmod 3m'^8\) since \(3\nmid m/m'\).
Subtracting the two congruences shows that the second
test holds precisely for \(v'\preceq t\). All such
predecessors are therefore necessary.

Otherwise put \(r=m'/\gcd(m',m)>1\).
Every prime of \(r\) exceeds \(L\), by our choice of
residues. In particular \(r\) is prime to \(M\).
By \eqref{eq:pmass91} we have
\[
    L<m'\ll_M Z^{1/7},\qquad r\ge m'/m,\qquad
                      b+m'a\equiv0\bmod r^8 .
\]
For each \(m'\) the last condition selects one residue
of the box variable \(v\) for each \(u\).
For \(m'>(\log Z)^2\) the sum of the resulting counts is
\[
 \ll \sum_{m'>(\log Z)^2}\frac{m^8 H^2}{m'^8}
                  +O_M(H Z^{1/7})=o_M(H^2/\log Z).
\]
We give the upper sieve for the remaining moduli to
keep the factor \(1/\log Z\) also at fixed \(m'\).

\paragraph{A uniform upper bound.}
Put \(J=r^8\le(\log Z)^{16}\). Let \(g(\ell)\) be the
fraction of pairs modulo \(\ell\) on which \(F\) vanishes.
We have \(g(\ell)\le 4/\ell\) and
\[
           \prod_{\ell\le y}(1-g(\ell))\asymp1/\log y
                    \qquad(y\ge3).
\]
Indeed for \(\ell>3\) we have
\(g(\ell)=(1+(\ell-1)\nu_\ell)/\ell^2\) with
\(\nu_\ell\) the number of degree-one primes over
\(\ell\) in \(K\). Apply Mertens' theorem for prime
ideals, since higher residue degrees and second powers
have convergent reciprocal sums. Equivalently the estimate
follows by partial summation from the prime ideal theorem
for this fixed field with its classical error term.

Use squarefree \(d\le D=Z^{1/40}\) supported on
\(L<\ell\le D^\delta\), \(\ell\nmid r\), with
\(0<\delta<1\) a sufficiently small absolute constant.
Extend \(g\) multiplicatively to squarefree integers.
For \(k\) a least common multiple of two such \(d\),
the count in the additional class with \(k\mid F(a,b)\)
is
\[
       (H^2/J)g(k)+O(Hk+Jk^2).
\]
There are \(J k^2g(k)\) residue pairs modulo \(Jk\)
by the Chinese remainder theorem. Count each coordinate
up to an error of one to get this formula.

For completeness put \(h(\ell)=g(\ell)/(1-g(\ell))\),
extend multiplicatively, and let
\(G=\sum_{d}h(d)\) over the indicated indices.
Choose real weights by the triangular equations
\[
          \sum_{d:\,j\mid d}\lambda_d g(d)
                           =\mu(j)h(j)/G .
\]
Inversion gives \(\lambda_1=1\) and
\(|\lambda_d|\le1/g(d)\le d^2\). The quadratic form
\(\sum_{d,e}\lambda_d\lambda_e g([d,e])\)
equals \(1/G\), by inserting
\(1/g((d,e))=\sum_{j\mid(d,e)}1/h(j)\).
Majorise the prime indicator by
\((\sum_{d\mid F(a,b)}\lambda_d)^2\), valid since
the prime values exceed \(D\). The count is at most
\[
        \frac{H^2}{JG}+O(H D^8+J D^{10}).
\]
In the full Euler product for \(G\), before truncation
at \(D\), the weighted mean of \(\log d\) is
\(\sum_\ell g(\ell)\log\ell\ll\delta\log D\).
Thus at least half the mass survives for small fixed
\(\delta\). By the product estimate and
\(\prod_{\ell\mid r}(1-g(\ell))^{-1}\le r\)
we obtain \(G\gg\log Z/(r\log L)\).
Summing over the small \(m'\) gives at most
\[
       O\left(\frac{H^2}{\log Z}\,
             (\log L)m^7\sum_{m'>L}m'^{-7}\right)
                              +o_M(H^2/\log Z).
\]
The implied constant in the first term is absolute.
First choose \(L\) large for the fixed \(m\), then take
\(Z\) large for the resulting progression. The excluded
pairs cannot account for all the distinct primes.
Testing complete finite lists proves effectiveness, without
requiring effective error terms in the prime asymptotic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:prime91}]
Start with empty support and dovetail the enumeration of
\(W\) with a countable list of Frobenius requirements.
For each previously unseen pair \((t,j)\) use
Lemma~\ref{lem:oneprime91} once. For auxiliary steps
visit every finite Galois extension of \(\Q\) and every
conjugacy class infinitely often, as in
Theorem~\ref{th:uniform89}. Test compatibility with
\(47\bmod60\) by restriction in the compositum with
\(\Q(\zeta_{60})\). In each compatible case Chebotarev
supplies \(\gg Z/\log Z\) candidate primes between
\(Z\) and \(2Z\). Lemma~\ref{lem:plane91}(i) permits us
to add one without changing the list. Require each new
prime to exceed all earlier primes, \(2^{i^2}\), and
a point where \(b_0\) reaches \(i\), for the \(i\)-th
addition. This gives the stated recursion and sparsity.
The auxiliary steps give exactly the uniform decisions
of Theorem~\ref{th:uniform89} by its Frobenius argument,
with the single permitted class of \(\Q(\zeta_{60})\)
in place of its initial finite condition.

Every solution over \(R\) is already defined over some
finite stage. No old pair can acquire a new parameter
because its congruence condition is independent of
the support. Thus the resulting list gives precisely (i).
The unit calculation preceding Lemma~\ref{lem:finite91}
gives \eqref{eq:orbit91}. The equality \(p u^3=p'\)
for primes implies \(p=p'\) by valuations and then
\(u=1\). At a predecessor \(v\) the two coordinates are
\[
                X=(a+1)/3,\qquad
                Y=\big((b+f(v)a)/f(v)^8-1\big)/3 .
\]
These are positive integers since they are so at the
chosen parameter \(t\) and \(0<f(v)\le f(t)\).
Finally the surface is the graph of \(1/F\) over the
complement of three geometric lines in the plane. This
proves the geometric assertions.
\end{proof}

\subsection{An input domain of density close to one}

\begin{corollary}\label{cor:large91}
For every rational \(\epsilon>0\) one can compute an
increasing sequence of nonnegative integers \(t_i\)
forming a recursive set of computable natural density
greater than \(1-\epsilon\). On these parameters one
support as in Theorem~\ref{th:prime91} gives the
distinct output counts of a universal enumeration on
input \(i\), using just the points in
\(\Z_{>0}^2\times\mathcal P_S\).
In particular solubility of \eqref{eq:surface91} in
\(R^3\) is computably enumerable complete even on this
input domain. The same holds over any intermediate
domain between the two displayed witness domains.
\end{corollary}

\begin{proof}
For \(N\ge2\), retain the \(t\ge N\) having no strict
predecessor \(v\ge N\). This is an antichain and is
decidable by testing \(N\le v<t\). For fixed \(v\) the
congruence \eqref{eq:order91} is
\[
 \frac{f(v)^8}{9}\ \bigm|\ (t-v)(1+3(t+v)).
\]
The second factor is a unit at three. At every other
prime dividing \(f(v)\) the two linear factors have
distinct roots, since \(4f(v)=3+9(1+6v)^2\).
There are at most \(2^{\omega(f(v)/3)}\le f(v)\) classes
modulo \(f(v)^8/9\), where \(\omega\) counts distinct
prime factors. If \(v<t\le Z\) then
\(3f(v)^8\le f(Z)\), hence \(v\ll Z^{1/8}\).
The number excluded by strict predecessors at least \(N\)
is therefore bounded by
\[
     9Z\sum_{v\ge N} f(v)^{-7}
       +\sum_{v\ll Z^{1/8}}f(v)
        \le 9Z\sum_{v\ge N}v^{-14}+O(Z^{3/8}).
\]
Finite unions of the residue conditions have computable
density, unchanged by deleting their finite initial
segments. The displayed tail bound proves existence
and computability of the density and allows the required
choice of \(N\).

Enumerate the antichain in increasing order. Include
\((t_i,j)\) in \(W\) exactly when the universal
enumeration at input \(i\) prints \(j\).
No other parameter in this list can contribute a direction
at \(t_i\). The order formula and \eqref{eq:orbit91} now
give the count. Using program codes that print a single
symbol upon halting gives the completeness assertion.
\end{proof}

The change \(i\mapsto t_i\) is computable and of linear
growth. It need not be polynomial. For example \(0\preceq
3^8\), so every direction obtained at \(3^8\) also occurs
at zero. More generally no nonconstant integer polynomial
with nonnegative values on \(\mathbb N\) can have range
in an antichain. Fix one value \(v\), and add large
multiples of \(3f(v)^8\) to its argument. The new value
is strictly larger and has \(v\) as a predecessor.

\section[A single common prime on a plane cubic]{Exact counts with one common denominator prime on a plane cubic}
\label{sec:cusp92}

The quartic in Theorem~\ref{th:prime91} has a whole unit
orbit for each output. We now retain the direction itself
in two coordinates. This gives a plane cubic, with one
common prime in both denominators and no extra points
from rescaling. A third variable suffices for polynomial
dependence on the input. The counts will stay unchanged
over certain extensions of the coefficient ring.

\subsection{The equation and the arithmetic statement}

Fix any odd integer \(h\ge1\) and a prime \(q>13\)
with \(h\mid q-1\). Let \(L\) be the degree \(h\)
subfield of \(\Q(\zeta_q)\). It is cyclic and totally real.
Put \(k=4h+3\), and use
\begin{equation}\label{eq:cusp92}
\begin{aligned}
 m&=t,& y&=1-2m^3Y,\\
 J&=m^{k-1}(3Z-1)-y,& x&=mJ,\\
 C(t,Y,Z)&=J^3-Yy^2 .
\end{aligned}
\end{equation}
For \(m\ne0\), the affine change of coordinates gives
\[
            2m^3 C=y^3+2x^3-y^2.
\]
In particular the family is constant up to affine
equivalence over the field. It is the integral conditions
on the new coordinates which vary with \(t\).

Let \(D_0\ge q\) be a sufficiently large power of \(q\),
specified in the proof. Define
\begin{equation}\label{eq:tag92}
 \begin{aligned}
 T(e,w)&=3\big((u^2+v^2)^2+u^2\big),\\
 u&=D_0\big((6e+1)^2+36\big),\qquad v=3(4qw+1).
 \end{aligned}
\end{equation}
Fix a primitive root \(\gamma\bmod q\). We permit only
rational primes \(p\) with
\[
          p\equiv47\bmod60,\qquad p\equiv\gamma\bmod q .
\]
Every such prime is inert in \(L\), with residue field of
cardinality \(p^h\equiv3\bmod4\) and \(2\bmod3\).
Call a rational integer \(t\) admissible if \(t\ge D_0\),
\(\gcd(t,2q)=1\), \(\nu_3(t)=1\), and no permitted prime
divides it. Every \(T(e,w)\) on integer arguments is
admissible. At two and three use that \(u\) is a unit
and \(v\) is odd and divisible by three. At \(q\) the value is \(3^5\)
modulo \(q\). At a permitted prime neither \(u\) nor
\((u^2+v^2)^2+u^2\) can vanish, since \(-1\) is a
nonsquare.
Write \(\mathbb N=\{0,1,\ldots\}\).
For \(W\subseteq\Z\times\mathbb N\) put
\(W_e=\{j:(e,j)\in W\}\) on integer inputs and
\(W_e=\varnothing\) otherwise.

\begin{theorem}\label{th:cusp92}
Let \(W\) be computably enumerable, and let \(b_0\)
be a computable nondecreasing unbounded function as in
Theorem~\ref{th:prime91}. There are an infinite recursive
set \(S\) of rational primes inert in \(L\), all
\(47\bmod60\), and a computable function
\((e,j)\mapsto w_{e,j}\in\Z_{>0}\) on \(\Z\times\mathbb N\)
with the following properties.
\begin{enumerate}
\item Simultaneously for every ring
\(\Z[S^{-1}]\subseteq B\subseteq\mathcal O_L[S^{-1}]\)
and every \(e\in B\), the solutions in \(B^3\) of
\begin{equation}\label{eq:ternary92}
                  C(T(e,w),Y,Z)=0
\end{equation}
are in bijection with \(W_e\). For \(j\in W_e\)
there is just one solution with \(w=w_{e,j}\).
The two remaining coordinates are positive rational
numbers with the \emph{same} reduced denominator \(p\in S\).
Distinct pairs \((e,j)\) use distinct primes.
\item For any admissible integer \(t\), the plane cubic
\(C(t,Y,Z)=0\) has at most one point in \(B^2\).
At \(t=T(e,w_{e,j})\) it has a point if and only if
\((e,j)\in W\). Its projective model is geometrically
integral with one ordinary cusp, which gives no ring point.
\item The set \(S\) satisfies
\(\#(S\cap[1,X])\le b_0(\lfloor X\rfloor)\)
and \(\sum_{p\in S}p^{-\epsilon}<\infty\)
for every \(\epsilon>0\). Over the localisation at \(S\)
of every order in any number field, single equations of
degree at most two are decidable uniformly.
\end{enumerate}
The polynomial in \eqref{eq:ternary92} has degree \(12k-9\)
in its three witnesses, hence degree \(75\) when \(h=1\).
The support and the positive integers \(w_{e,j}\) can
be constructed effectively.
\end{theorem}

\begin{example}\label{ex:primecusp92}
For the coordinate calculation alone take \(k=7\),
\(m=3,\ a=41,\ b=10\cdot3^7-3a=21747\).
Then \(p=41^3+2\cdot21747^3=20569704868367\) is prime
by trial division, \(p\equiv47\bmod60\), and
\[
              Y=\frac{380920459249}{p},\qquad
              Z=\frac{6856568295059}{p}.
\]
Indeed \(pY=(b/3)^3\) and \(3pZ=p+10a^2\),
giving \(y=a^3/p,\ x=a^2b/p\).
This verifies the coordinate identities at a small
modulus. The example lies below the input cutoff
and does not prescribe a member of the final support.
\end{example}

The three-witness statement gives actual counts over
the whole indicated ring. For a universal enumeration,
the two-witness statement gives computably enumerable
complete solubility for plane cubics, even with the
promise of at most one point. The reduction to the
binary cubic uses a computable parameter, whereas the
ternary equation uses an integer polynomial in the input.
The prime set depends on the construction. Neither equation
gives an undecidability result over the ordinary integers.

\subsection{Recovering a direction from the cusp}

Away from the origin on \(y^3+2x^3=y^2\) the ratio
\(r=x/y\) gives
\begin{equation}\label{eq:direction92}
      y=\frac1{1+2r^3}=\frac{a^3}{F(a,b)},\qquad
      x=\frac{r}{1+2r^3}=\frac{a^2 b}{F(a,b)},\qquad
      r=b/a,\quad F(a,b)=a^3+2b^3 .
\end{equation}
The equation in the chart \(y\ne0\) is
\(y(1+2r^3)=1\). This proves geometric integrality
since the curve has no component on \(y=0\).
The projective equation is \(y^3+2x^3=y^2 z\).
The partial derivatives give just the one singularity
at \([0:0:1]\), an ordinary cusp since the tangent has
intersection multiplicity three.

We may omit finitely many permitted primes from the
construction of \(S\). Use \(\mathcal V\) for the set of
\(t\in L\) with all real conjugates at least \(D_0\),
integral outside permitted primes, with valuation zero
over \(2q\), valuation one over three, and nonpositive
valuation divisible by four at every permitted prime.
An integer belongs to \(\mathcal V\) precisely when
it is admissible. Inertness gives a unique expression
\(t=n/d\) with \(n\in\mathcal O_L\), \(d>0\) a fourth
power of a rational integer and \((n,d)=1\) as ideals.
Define
\[
  \mu_t=n,\qquad \mathfrak m_t=(\mu_t),\qquad M_t=N_{L/\Q}\mu_t .
\]
No permitted prime divides \(\mu_t\).
For every embedding \(\sigma\) we have
\(\sigma\mu_t\ge D_0 d\).

For a finite support \(D\) of permitted primes put
\(A_D=\mathcal O_L[D^{-1}]\). At any \(t\in\mathcal V\cap A_D\)
the equation \(y=1-2m^3Y\) precludes \(y=0\), already
at three. A direction \(r=b/a\) with \(a\ne0\) gives
a point of \(A_D^2\) exactly under the following conditions.
\begin{enumerate}
\item At each finite prime \(\mathfrak l\) outside \(D\)
the order of \(F(a,b)\) is three times the minimum
of the orders of \(a,b\).
At places over two, \(a\) has this minimum order.
\item At each \(\mathfrak l\mid\mathfrak m_t\), \(a\)
has minimum order, and
\begin{equation}\label{eq:local92}
       r+t+t^k\equiv0\bmod 3\mathfrak m_t^k
\end{equation}
locally at \(\mathfrak l\).
\end{enumerate}
Indeed take a locally primitive pair at each place.
At an odd prime dividing \(F(a,b)\) both coordinates
would be units, contradicting integrality of \(y\).
Over two, \(y\) must be a unit. If \(a\) is a nonunit,
then \(b\) is a unit, \(F\) has the order of two and
\(y\) has positive order. At divisors of \(\mathfrak m_t\)
we have \(y\equiv1\bmod m\), so \(a\) is a unit and
\[
           r+m=m^k(3Z-1)/y.
\]
This gives \eqref{eq:local92} since \(y\equiv1\bmod3\)
at places above three. Conversely the first condition
makes \(x,y\) integral and \(1-y\) divisible by two
outside \(D\). The second gives \(r\equiv0\bmod m\)
locally at every prime of \(\mathfrak m_t\), hence
\(y\equiv1\bmod m^3\) there by \eqref{eq:direction92}. Thus
\[
        Y=\frac{1-y}{2m^3},\qquad
        Z=\frac{1+y(r+m)/m^k}{3}
\]
are integral outside \(D\), including above three as
claimed. In particular the first condition is independent
of \(t\), and the second is independent of \(D\).

\subsection{The finite lists over the extension}

Choose one nonzero integral ideal \(\mathfrak c\) in
each ideal class of \(L\) and disallow the primes below
their divisors. Represent every direction by \(a,b\)
with \((a,b)=\mathfrak c\) for the appropriate class.
We first list directions satisfying condition (i) above.
For the full list retain pairs of a direction and
\(t\in\mathcal V\) satisfying (ii), without requiring
\(d\) to be inverted yet.

\begin{lemma}\label{lem:extensionlist92}
Both lists are finite and computable. One may choose
\(D_0\) so that the full list is empty when \(D\) is empty.
For bounded \(\#D\) and primes of \(D\) at most \(X\),
representatives of directions on the first list can be
chosen with absolute logarithmic heights at most \(X^{o(1)}\).
\end{lemma}
\begin{proof}
Let \(\theta=\sqrt[3]2\) and \(\zeta=\zeta_3\).
The polynomial \(X^3-2\) is irreducible over \(L\)
since its real root generates a nonnormal field, whereas
every subfield of \(L\) is Galois over \(\Q\).
The three factors \(a+\zeta^j\theta b\) are units in
\(L(\theta,\zeta)\) away from \(D\) and the fixed ideal
representatives. Use the unit equation of
Lemma~\ref{lem:finite91} in this field. The same ratio
recovers the projective direction. The effective unit
bound~\cite{GY36} gives a finite search and
Lemma~\ref{lem:twounits88} gives projective logarithmic
height \(X^{o(1)}\). To balance the chosen representative,
reduce the vector of logarithms of
\(\max(|\sigma a|,|\sigma b|)\), after subtracting
its mean, modulo the lattice of ordinary units of \(L\).
Its mean is the projective logarithmic height plus
\(h^{-1}\log N\mathfrak c\). This proves the stated
bound on individual heights.

For an entry of the full list, at each
\(\mathfrak l\mid\mathfrak m_t\) the order of \(r+m\)
is at least \(k\) times the order of \(m\), and equality
holds at primes above three. Consequently
\[
    0\ne d b+\mu_t a\in\mathfrak m_t^k,\qquad
    M_t^{k-1}\le\prod_\sigma
             (|\sigma a|+|\sigma b|/3).
\]
The bound follows by taking norms. There are finitely
many effectively enumerable \(t\) under a bound on \(M_t\),
since \(1\le d\le\sigma n\le M_t\) for all
embeddings. At the empty support choose a power
\(D_0\) of \(q\) so large that \(M_t\ge D_0^h\)
exceeds the bounds obtained from all the first-list
directions. We may increase it later.
\end{proof}

\begin{lemma}\label{lem:extensionplane92}
Fix \(D\). Among permitted primes \(p\le X\),
at most \(X^{2/3+o(1)}\) add a direction to the first
list. Among positive pairs \(a,b\le c X\), for fixed
\(c\), giving a permitted prime \(p=F(a,b)\notin D\),
at most \(X^{1+o(1)}\) introduce any direction other
than \([a:b]\).
\end{lemma}
\begin{proof}
At \(p\) the polynomial \(X^3-2\) has one simple root
and an irreducible quadratic both over \(\F_p\) and over
\(\F_{p^h}\), since \(h\) is odd. In \(L(\theta)\)
only the relative degree-one prime over \(p\) can divide
\(a'+b'\theta\) for the representative of a new
direction. The other prime would imply both \(a',b'\)
vanish modulo \(p\).
The relative degree-one prime is generated by the same
\(\pi\) as the degree-one prime in \(\Q(\theta)\).
Indeed \(\pi\) has norm of absolute value \(p\) there,
so its absolute norm in the compositum has absolute value
\(p^h\). It is divisible by the indicated prime of that norm.
Such a generator exists by the class number calculation in
Lemma~\ref{lem:plane91}. For a prime in the second assertion
we take \(\pi=a+b\theta\).

Hence \(a'+b'\theta=\eta\pi^j\) where \(j\ge1\)
and \(\eta\) is a unit outside the old and fixed places.
The preceding lemma bounds \(j\) and the logarithmic height
of \(\eta\) by \(X^{o(1)}\), using a balanced \(\pi\)
in the first case and \(p=O_c(X^3)\) in the second.
There are \(X^{o(1)}\) choices for \(j,\eta\) in the
fixed unit lattice. Apply the coefficient of \(\theta^2\)
over \(L\) to \(\eta\pi^j\).
For the first assertion the same three-coordinate
polynomial as in Lemma~\ref{lem:plane91} is nonzero,
since an integral basis of \(\Q(\theta)\) is an
\(L\)-basis of \(L(\theta)\) and the differential
at one is nonzero. Its integral grid has side
\(O(X^{1/3})\). In the second assertion the polynomial
in \(a,b\) vanishes identically only for \(j=1\) and
\(\eta\in L^\times\), giving the original direction.
The two grid estimates therefore give the stated bounds.
\end{proof}

\subsection{Counting algebraic parameters and isolating the input}

For \(U\ge2\) there is an effective estimate
\begin{equation}\label{eq:countcusp92}
 \#\{t\in\mathcal V:M_t\le U\}
       \ll_h U^\alpha(1+\log U)^h,\qquad
           \alpha=1+\frac1{4h}.
\end{equation}
There are at most \(U^{1/(4h)}\) fourth powers \(d\)
since \(d^h\le M_t\). The positive conjugates of
\(n\) have product at most \(U\). Split each
coordinate into intervals \([2^i,2^{i+1})\), \(i\ge0\).
There are at most \((1+\log_2 U)^h\) choices of boxes
with volume at most \(U\) for each relevant box.
Every half-open unit cube contains at most one such
algebraic integer since a nonzero difference has absolute
norm at least one. This proves the estimate.

Call an admissible integer \(t\)
isolated if the only \(s=n/d\in\mathcal V\) satisfying
\begin{equation}\label{eq:predecessor92}
           dt-\mu_s\in\mathfrak m_s^{k}
\end{equation}
is \(s=t\). Indeed \(t\) itself always satisfies this
test. It is decidable since \(\mathfrak m_s\mid (t)\)
is necessary. For an integral ideal \(\mathfrak a\ne0\)
let \(\rho(\mathfrak a)>0\) generate \(\mathfrak a\cap\Z\).
We have \(\rho(\mathfrak a)^h\ge N\mathfrak a\).
If \(\mathfrak a\) has no ramified prime divisor then
\(\rho(\mathfrak a^k)=\rho(\mathfrak a)^k\).

\begin{lemma}\label{lem:isolatedcusp92}
Given any rational \(\varepsilon>0\), \(D_0\) can be
chosen effectively so that for each \(e\in\Z\) the
positive \(w\) giving an isolated \(T(e,w)\) have
computable natural density greater than \(1-\varepsilon\).
\end{lemma}
\begin{proof}
Fix \(e\) and write \(t=T(e,w)\) with \(1\le w\le X\).
For a strict predecessor \(s\) in \eqref{eq:predecessor92}
the difference is nonzero. Its norm gives
\[
             M_s^{k-1}\le(1+t/3)^h\ll_e X^{4h}.
\]
The implicit constant here may also depend on \(D_0,q\).
No prime above \(q\) divides \(\mathfrak m_s\)
because \(q\nmid t\).
Remove all primes above three from \(\mathfrak m_s\),
obtaining \(\mathfrak a\) of norm \(M_s/3^h\).
Every prime below \(\mathfrak a\) is at least five
and unramified. Write \(\rho=\rho(\mathfrak a)\).

For \(p^j\Vert\rho\) select one prime over \(p\) of
exponent \(j\) in \(\mathfrak a\). In the corresponding
local field the polynomial \(dT(e,w)-\mu_s\) in \(w\)
has degree four and unit leading coefficient \(3d(12q)^4\).
Factor it over the algebraic closure of the local field,
normalising the valuation of \(p\) to one. An integer
solution must be within \(p^{-kj/4}\) of one of its
four roots. The integers in such a ball form at most
one class modulo \(p^{\lceil kj/4\rceil}\).
Consequently each \(s\) excludes at most
\[
                 4^{\omega(\rho)}(X/\rho^{k/4}+1)
\]
integers. We have \(\rho\le M_s\), and for every \(\delta>0\)
the bound \(4^{\omega(\rho)}\ll_\delta M_s^\delta\)
has an effective constant by separating small primes.

Take \(\delta=1/(16h)\). Then
\[
     \alpha+\delta<\frac{k-1}{4h},\qquad
                      \alpha+\delta<\frac{k}{4h}.
\]
The first inequality and \eqref{eq:countcusp92} bound
the sum of the endpoint errors by \(o_e(X)\).
By the second inequality the sum of the main terms
divided by \(X\) is bounded by a convergent series with
an effective tail. Indeed the bound for the block
\(U\le M_s<2U\) is
\(O_h(U^{\alpha+\delta-k/(4h)}(1+\log U)^h)\).
Take \(D_0\) large enough that the tail starting at
\(D_0^h\) is below \(\varepsilon\).
Each finite truncation is periodic except for the
finitely many equalities \(s=T(e,w)\) in the truncation.
The same tail estimate proves existence and computability
of the density.
\end{proof}

\subsection{A prime for one isolated parameter}

\begin{lemma}\label{lem:choosecusp92}
Fix \(D\) and an isolated \(t\). Arbitrarily large
permitted primes can be added so that the full list
gains just one entry, at \(t\), with direction
\([a:b]\) for positive rational integers \(a,b\)
satisfying \(F(a,b)=p\).
\end{lemma}
\begin{proof}
Use \(m=t\). Choose \(L_0\) larger than \(q,m\)
and all fixed excluded and old primes. Repeat the
construction of Lemma~\ref{lem:oneprime91}, now taking
the step
\[
      B=3m^k\cdot4\cdot5
          \prod_{\substack{5<l\le L_0,\ l\nmid m\\l\ {\rm prime}}}l .
\]
Modulo \(3m^k\) choose \(a\) equal to \(3\) on its
five-primary part and \(-1\) on its part prime to five.
Take \(b\equiv-a(m+m^k)\) there. Thus \(a\) is a unit
modulo \(3m^k\). When \(5\mid m\) the norm is
\(3^3\equiv2\bmod5\), and any lift to the extra factor
of five in \(B\) works. When \(5\nmid m\), prescribe
\((0,1)\) separately modulo five. At four take \((1,1)\).
Take \((0,1)\) at every remaining prime of the step
outside \(q\) and \(3m^k\).
At \(q\) prescribe \(a^3+2b^3\equiv\gamma\) with
\(b\not\equiv0\). Such a choice exists by the Hasse
bound for the smooth projective plane cubic
\(a^3+2b^3=\gamma z^3\) over \(\F_q\). The lower bound
\(q+1-2\sqrt q\) exceeds six, the maximum number of
points on \(bz=0\).

In the translated box of side \(H=X(\log X)^{-c}\)
of Lemma~\ref{lem:oneprime91} the same theorem of
Heath-Brown and Moroz~\cite[Theorem~2]{HBM91} supplies
\(\gg H^2/\log X\) distinct prime values, with a lower
bound constant independent of \(L_0\). All prescribed
norms are units at the primes of the step and the local
factor comparison is identical. Each pair is primitive,
satisfies (i) after inverting \(p\), and satisfies (ii)
at \(t\). By Lemma~\ref{lem:extensionplane92}, pairs
introducing another direction cost \(O_B(X^{1+o(1)})\).

Suppose this direction passes also at \(s=n/d\in\mathcal V\).
At every prime of \(\mathfrak m_s\) the order of
\(b\) is the order of \(\mathfrak m_s\) by
\eqref{eq:local92}, since \(a\) is a unit there.
The same is true at every prime of \((m)\).
If \(\mathfrak m_s\mid(m)\), subtract the two
congruences modulo \(\mathfrak m_s^k\) to get
\eqref{eq:predecessor92}. Hence \(s=t\).

Otherwise let \(\mathfrak r\ne(1)\) be the part of
\(\mathfrak m_s\) coprime to \((m)\), and put
\(R=\rho(\mathfrak r)\). All its prime divisors exceed
\(L_0\) by the conditions on \(b\). We have
\[
        R^h\ge N\mathfrak r\ge M_s/m^h,\qquad
        d b+\mu_s a\equiv0\bmod\mathfrak r^k,\qquad
        M_s\ll_B X^{h/(k-1)} .
\]
The middle condition, possibly empty, selects a single
residue of the second box coordinate modulo \(R^k\)
for each first coordinate. The admissible pairs are periodic in
both coordinates modulo \(R^k\) and there are at most
\(R^k\) admissible pairs of residues in that square.
These facts follow by contraction to \(\Z\), since
\(d B\) is a unit at every prime of \(\mathfrak r\).
They suffice for the upper sieve.

Here are the bounds with the new parameters. For
\(M_s>(\log X)^2\), summing the elementary counts gives
\[
 \ll H^2m^k\sum_{M_s>(\log X)^2}M_s^{-k/h}
          +O_B(H X^{3h/(2(k-1))})=o_B(H^2/\log X).
\]
Indeed \eqref{eq:countcusp92} gives \(O_h(U^{3/2})\)
parameters up to \(U\), and \(k/h>4\).
For \(M_s\le(\log X)^2\), \(R\le M_s\), so
\(J_0=R^k\le(\log X)^{2k}\).
Apply the upper sieve of Lemma~\ref{lem:oneprime91}
with \(J_0\) in place of its \(J\). To see that the
same estimate applies, let \(A\le J_0\) be the number
of admissible pairs modulo \(J_0\). For a squarefree
sieving modulus \(j\) coprime to \(BJ_0\) the number
of residue pairs modulo \(J_0 j\) is
\(A j^2 g(j)\), in the notation of that proof.
Thus the leading term is \(AH^2 g(j)/J_0^2\)
and the error remains \(O(Hj+J_0 j^2)\).
The same weights give an upper bound
\[
       \ll\frac{H^2\log L_0}{R^{k-1}\log X}
          +O(H X^{8/40}+J_0 X^{10/40}).
\]
The sum of the errors is negligible. The main terms
sum to at most a constant depending on \(h\) times
\[
     \frac{H^2}{\log X}m^{k-1}\log L_0
                         \sum_{M_s>L_0} M_s^{-(k-1)/h}.
\]
The factor after \(H^2/\log X\) tends to zero with
\(L_0\) for fixed \(m\), by the same counting bound.
Choose \(L_0\) first and then take \(X\) sufficiently
large. This leaves arbitrarily large prime values.
\end{proof}

\subsection{Recovering the integer input}

If \(e,w\in\mathcal O_L[S^{-1}]\), then
\(T(e,w)\in\mathcal V\). In fact this value is at least
\(D_0\) at every real embedding, and the same residue
arguments apply to integral local arguments as before.
At any permitted prime where an argument has a pole,
at least one of \(u,v\) has a pole. Then \(u^2+v^2\)
has order twice the smaller order of \(u,v\), since
\(-1\) is a nonsquare. Its square dominates \(u^2\).
This gives precisely a fourth power denominator.

Moreover, an ordinary integral value forces both
arguments to be ordinary integers. The valuation
calculation first makes them algebraic integers.
Then \(N=T(e,w)/3\) is a rational algebraic integer.
All conjugates \(s_i\) of \(u^2+v^2\) satisfy
\[
          0\le s_i,\qquad s_i^2\le N\le s_i^2+s_i .
\]
Consequently all lie in \((\sqrt N-1/2,\sqrt N]\).
A difference between \(u^2+v^2\) and a Galois conjugate
is an algebraic integer all of whose conjugates have
absolute value less than one. Its norm forces it to
vanish. Hence \(u^2+v^2\) and then \(u^2,v^2\)
are rational integers. Since \(h\) is odd this forces
\(u,v\) rational, then \(6e+1\) rational by the same
argument. The integrality of \(e,w\) gives the claim.
On \(\Z^2\) the map is injective. The integer part of
\(\sqrt N\) recovers \(u^2+v^2\), the sign of \(u\)
is positive, and the residues of \(v/3\) modulo four
and \(6e+1\) modulo six recover the remaining signs.

\begin{proof}[Proof of Theorem~\ref{th:cusp92}]
Choose \(D_0\) by Lemmas~\ref{lem:extensionlist92}
and~\ref{lem:isolatedcusp92}, with \(\varepsilon=1/2\).
Define \(w_{e,j}\) to be the \((j+1)\)-st positive integer
giving an isolated \(T(e,w)\) for this input.
This choice is computable independently of membership in
\(W\). When \((e,j)\) first appears, use
Lemma~\ref{lem:choosecusp92} at \(t=T(e,w_{e,j})\).
Choose \(p>|1-2m^3|\) as well. Search by enumerating
pairs and testing the entire new finite list.
For the auxiliary steps add primes in every compatible
Frobenius class infinitely often as in the proof of
Theorem~\ref{th:prime91}, now using the single prescribed
class modulo \(60q\). Lemma~\ref{lem:extensionplane92}
allows these additions without changing even the
first list. The finitely many disallowed primes do
not affect any compatible class. The same growth
cutoffs give recursion, sparsity and the quadratic
decision algorithm by the argument of
Theorem~\ref{th:uniform89}.

Every solution over the largest ring gives a full list
entry at a finite stage. Since the congruence conditions
were tested even before the denominators of the
parameters became available, the union of the lists is
exactly the set of designated entries. Thus the parameter
is an ordinary integer, and the preceding recovery argument
identifies \(e,w\). In the binary question the same
list test applies directly at every admissible integer \(t\).

At a designated entry the formulas for the two witnesses
are
\begin{equation}\label{eq:coordinates92}
      Y=\frac{b^3}{m^3p},\qquad
      Z=\frac{1+a^2(b+ma)/(p m^k)}{3}.
\end{equation}
They are positive rationals integral outside \(p\)
by the local tests, hence belong to every indicated ring.
Both have order exactly \(-1\) at \(p\). Indeed neither
\(a\) nor \(b\) is divisible by \(p\), and \(p\mid b+ma\)
would force \(p\mid1-2m^3\). The bijection on the
complement of the cusp gives uniqueness. Finally \(m\)
has degree four in \(w\) after substitution, so that
\(J^3\) has degree \(3(4(k-1)+1)=12k-9\),
strictly greater than the degree of \(Yy^2\).
\end{proof}

\section[Normalisation with the same counts]{Normalisation without changing any witness count}
\label{sec:smooth92}

In the preceding result we removed a unit orbit by passing
to a curve with a cusp. Its singularity is irrelevant to the
ring points, but it is intrinsic to the problem of giving
a plane model with precisely this normalisation. We give
smooth equations and quantify the remaining denominator
constraint.

Use \(C,m,J,y\) from \eqref{eq:cusp92}. Introduce \(V\)
and the three equations
\begin{equation}\label{eq:minor92}
          yV=J^2,\qquad yY=JV,\qquad JY=V^2.
\end{equation}
Over the totally real field, their conjunction can be
replaced by the sum of the squares of the three differences.
The assertion of smoothness below refers to the system.

\begin{theorem}\label{th:smooth92}
Use the support of Theorem~\ref{th:cusp92} and the
same rings \(B\).
\begin{enumerate}
\item At every admissible integer \(t\), projection
to \(Y,Z\) is a bijection from the \(B\)-points of
\eqref{eq:minor92} to those of \(C=0\).
The same holds after \(t=T(e,w)\), for every \(e\in B\),
with \(w\) retained. The extra coordinate is positive
rational with the same prime denominator as \(Y,Z\).
\item At fixed admissible \(t\) the system is a smooth
geometrically integral affine curve over \(L\), isomorphic
to the projective line minus one closed point of degree
three. After substitution, for fixed \(e\), it is a smooth
geometrically integral surface. These are the normalisations
of the respective hypersurfaces.
\item Neither smooth variety becomes a smooth affine
hypersurface over \(L\) after taking a product with
any affine space.
\end{enumerate}
In particular one equation of degree four in three
witnesses has the same counts at fixed admissible \(t\).
There is also one equation in four witnesses with polynomial
input transformation and the exact counts of
\eqref{eq:ternary92}. Its witness degree is \(16(k-1)+4\).
\end{theorem}

\begin{proof}
The minors imply \(J^3=Yy^2\), and when \(y\ne0\)
there is a unique lift \(V=J^2/y\). The cusp is excluded
at three. Formula~\eqref{eq:coordinates92} gives
\[
                       V=\frac{ab^2}{m^2p}.
\]
Since \(m\mid b\) at a designated point and \(p\nmid abm\),
this proves the assertion on denominators and the existence
of the lift over every \(B\). For instance in
Example~\ref{ex:primecusp92} the third numerator is
\(41\cdot7249^2\).

For \(m\ne0\) make the invertible affine changes
\[
      x=mJ,\qquad z=m^2V,\qquad d=m^3Y,\qquad y=1-2d .
\]
The equations are exactly the minors
\(yz=x^2,\ yd=xz,\ xd=z^2\).
These are the equations of the twisted cubic in the
chart \(y+2d=1\). Explicitly the inverse parameter
is \([y:x]\) where \(y\ne0\) and \([z:d]\) where
\(d\ne0\). These charts cover and agree on their overlap.
The parametrisation is
\[
    [a:b]\longmapsto
              \frac{(a^3,a^2b,ab^2,b^3)}{a^3+2b^3}.
\]
Its omitted divisor is the single degree-three point
\(D_\infty\) given by \(a^3+2b^3=0\), by irreducibility
over \(L\). This proves the geometric assertions for
the curves and over the open set \(m\ne0\) in the
\(w\)-line.

Over the remaining geometric fibres \(m=0\), \(y=1\)
and \(J=-1\). On the open set \(y\ne0\) the minors
are isomorphic by projection to \(C=0\), which has
partial derivative \(-1\) in \(Y\) at \(m=0\).
These fibres are affine lines with \(Y=-1,V=1\)
and \(Z\) arbitrary. They contain no surface component,
since each point there is smooth of dimension two.
This proves smoothness and geometric integrality of the
whole surface. The same dimension argument for \(C=0\)
gives geometric integrality, using the product with the
cuspidal curve over \(m\ne0\). In both cases projection
is finite since \(V^2=JY\), and birational since it is
an isomorphism over \(y\ne0\). Hence it is the normalisation.

The canonical line bundle of \(U=\mathbb P^1_L\setminus D_\infty\)
is nontrivial. A nowhere vanishing regular differential
on \(U\) would have divisor on the projective line
supported on \(D_\infty\), of degree divisible by three,
whereas a canonical divisor has degree \(-2\).
For the surface, restrict its canonical bundle to a fibre at
a rational \(w\) with \(m\ne0\). The product description
gives the same nontrivial line bundle. This remains true
after multiplication by affine space, by restriction to
a constant section. The conormal sequence gives trivial
canonical bundle on every smooth affine hypersurface,
which proves (iii). Finally \(J\) has witness degree
\(4(k-1)+1\) after substitution and \(y\) degree \(13\).
The first minor has leading term \(-J^2\), of strictly
higher degree than the remaining minors. Squaring gives
the asserted degree. At fixed \(m\ne0\) the three minors
are quadratic and the sum has degree four.
\end{proof}

\begin{corollary}\label{cor:pole92}
For any fixed nonconstant regular function on \(U\) defined
over \(\Q\), there are an integer \(j\ge1\) and a
finite set of primes such that at every primitive
\((a,b)\in\Z^2\) with \(a^3+2b^3=p\) prime outside
that set, the value has \(p\)-adic order \(-j\).
\end{corollary}
\begin{proof}
The pole divisor is \(jD_\infty\) by irreducibility.
Write the function as \(H(a,b)/(a^3+2b^3)^j\) with
\(H\) a homogeneous rational form of degree \(3j\)
coprime to \(a^3+2b^3\). Exclude coefficient denominators
and primes dividing the nonzero resultant after clearing
denominators. At all other primes the primitive pair gives
a projective point modulo \(p\), and the numerator cannot
vanish there when the denominator does.
\end{proof}

Thus replacing either coordinate by a fixed nonconstant
regular function of the direction alone cannot make that
coordinate integral at arbitrarily many such primes.
This restriction does not apply to functions chosen
separately for each parameter.

\subsection{A restriction on two-witness polynomial inputs}

There is a separate obstacle to dropping \(w\) from
\eqref{eq:ternary92}. Suppose \(P(e,Y,Z)\) has integer
coefficients, and over \(\Q(e)\) its zero set is obtained
from a fixed affine variety by a parameter-dependent
isomorphism. Assume the inverse construction sending a
point of the fixed variety into the fibre is given by
polynomials in its coordinates with coefficients in
\(\Q[e]\), with no parameter denominators. More generally
allow a fixed integer denominator in those coefficients.
Assume that the two maps specialise to inverse isomorphisms
off a finite set of parameters.

\begin{proposition}\label{prop:open92}
Under these assumptions let \(R=\Z[S^{-1}]\). Suppose
that at some ordinary integer \(e_0\) outside the exceptional
set the fibre has an \(R\)-point. Then all ordinary
integers in some arithmetic progression through \(e_0\)
give \(R\)-points. In particular this family cannot realise
all computably enumerable sets by integer polynomial
substitution in the input.
\end{proposition}
\begin{proof}
Transport the given point to the fixed variety over \(\Q\).
Its images have coordinates \(g_i(e)/d\), with \(d>0\)
fixed and \(g_i\in\Z[e]\). The equations hold identically
as polynomial identities. For \(e\equiv e_0\bmod d\)
each new coordinate differs from its initial value by
an ordinary integer. The same proof works after any
nonconstant integer polynomial substitution, since the
exceptional preimage is finite. The squares form an
infinite computable set containing no infinite arithmetic
progression. A constant substitution cannot represent
that set either.
\end{proof}

This last proposition concerns only maps with fixed
denominators. The coordinate change \eqref{eq:cusp92}
uses parameter denominators in the reverse direction.
For that family a direct argument gives a stronger
conclusion on admissible parameters. Let \(g\in\Z[E]\)
be nonconstant with every \(g(i)\), \(i\in\mathbb N\),
admissible. Put \(t=g(i)\).
The necessary and sufficient congruence at another
integer \(s\) reads
\[
            r+s+s^k\equiv0\bmod 3s^k
\]
at primes of \(s\), so a direction at \(s\) also occurs
at \(t\) whenever \(s\equiv t\bmod3t^k\).
Indeed condition (i) for a direction is independent
of the input, and the congruence reduces to that at \(t\).
Consequently a negative answer at \(i\) forces negative
answers at every \(i'\equiv i\bmod 3g(i)^k\).
The complement of the squares is computable, but its
negative instances include no such progression. Thus
no support of permitted primes gives all computably
enumerable predicates by polynomial substitution through
admissible parameters in this specific binary family.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}